\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Joining annihilator tests and nowhere-zero vectors over the five-element field},
 pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathcal E}
\newcommand{\spn}[1]{\langle #1\rangle}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\PG}{PG}
\begin{document}

\title[Joining annihilator tests and nowhere-zero vectors]{Joining annihilator tests and nowhere-zero vectors over the five-element field}
\author{Nazeeh Abdul-Hadi}
\date{December 26, 2026}

\begin{abstract}
For any invertible matrix of order at most twenty-two
over the five-element field the nowhere-zero vectors
with nowhere-zero image span the full space.
We also give two exclusions for small blocking lists.
One uses a degree-five annihilator calculation on two
subspaces meeting in a single direction. In the other
we restrict cohomology classes to seven points to
deduce incidence conditions on their lifts.
The proof includes finite calculations with reproducible
programs and partial formal verification.
\end{abstract}
\maketitle

\section{Introduction}

A list of nonzero linear forms is \emph{blocking} if
every input is a zero of at least one of the forms.
Over $\F_5$ we prove the following three bounds.
Repeated labels count separately.

\begin{theorem}\label{main}
A list $M$ of rank $n$ over $\F_5$ is not blocking
in any of the following cases.
\begin{enumerate}
\item $n=12$, $|M|=27$ and at most $2r$ labels lie
in each proper $r$-dimensional subspace of the span.
\item $n=17$, $|M|=36$ and the same proper-subspace
bound holds.
\item $n\le22$ and at most $2r+1$ labels lie in
each $r$-dimensional subspace, including the span.
\end{enumerate}
\end{theorem}

For $A\in\GL_n(\F_5)$, combine the coordinate forms
with the row forms of $A$ and one further nonzero
linear form $v$. Each of the two bases contributes
at most $r$ labels to a space of dimension $r$.
Thus for $n\le22$ some $x$ has all entries of $x$
and $Ax$ nonzero and $vx\ne0$. Equivalently the
ordinary witnesses for $A$ span, since a proper
span is killed by a nonzero form. We use the
notation $\E(n)$ for the third assertion through
rank $n$. The assertion concerns homogeneous
avoidance. It does not assert the same additional
condition for arbitrary affine translates.

The Alon--Jaeger--Tarsi conjecture concerns the
two bases in arbitrary dimension over any finite
field with at least four elements \cite{AT}.
For the prime-field problem see \cite{NP,PW} and
the work covering all primes at least seven
\cite{Seven,WP,Jafari}. For bounded orders at
five see \cite{TCS,Oli,RSI} and
\cite{Small,Supports,Proj,Coll,Fibr,Piv,Res,Inc,Crit,Cubic,Polar,Columns}.
The ordinary assertion, including affine offsets,
holds through order twenty-six by \cite{Columns}.
The previous three endpoints corresponding to
Theorem~\ref{main} were eleven, sixteen and
twenty-one \cite{Polar}. The unbounded case at five
remains open here.

\subsection{Conventions and inputs}

Identify $M$ with a list of vectors in its span $V$.
A witness is a linear functional on $V$ taking
nonzero values on all labels, hence evaluation at
an input by duality. For $S\le V$ let $M(S)$
be the labels it contains. Write
\[
                \delta(S)=2\dim S-|M(S)|
\]
for its slack and call $-\delta(S)$ its surplus.
Write $\mathcal C_b(n)$ for the class of blocking
lists of length $2n+b$ in rank $n$ with nonpositive
proper surplus. A point, line and plane have vector
dimensions one, two and three. An independent set or
a relation always counts labelled positions.

The girth is the least size of a dependence. The
evaluation code consists of all words of values of
linear functionals. Let $d_j$ be the least support
size of a $j$-dimensional subcode, equivalently the
least number of labels missed by a codimension-$j$
subspace. We have $d_{j+1}\ge d_j+1$ by imposing
one zero, and use the Griesmer bound
$d_j\ge\sum_{i=0}^{j-1}\lceil d_1/5^i\rceil$ as in
\cite[Section~2]{Proj}. A pencil has dimension two.

We recall the avoidance tests of \cite[Section~2]{Columns}.
\begin{itemize}
\item For maximum surplus zero the list splits
into two independent sets by matroid partition
\cite{Ed}. In rank at most twenty-six complete
them to bases and use affine avoidance, allowing
one arbitrary forbidden value per position.
Consequently a solution on a subspace of maximum
surplus extends. In the quotient the remaining
positions have nonpositive surplus and their
exclusions are translated by the initial choice.
\item We have $\E(21)$. In these ranks we can allow
surplus two in dimension one or dimensions three
through sixteen. We call this the surplus test.
It follows by solving on a smallest subspace of
surplus two and extending \cite[Lemma~3.1]{Proj}.
In ranks five through eleven total surplus three
with proper surplus at most two and proper equality
only above dimension two suffices for homogeneous
avoidance. This is the recognition argument of
\cite[Lemma~9.1]{Small}, as in \cite{Crit,Polar}.
\item To homogenize affine exclusions $f(v)\ne b_v$,
take $v-b_v z$ in the direct sum with a new axis
and adjoin $z$ itself. Rescale a witness to give
value one on $z$. A space containing $z$ loses
one unit of surplus relative to its projection.
One missing $z$ projects injectively. Coincident
exclusions can always be simplified first.
\end{itemize}

\section{An annihilator test}

For a vector space $L$ over $\F_5$ put
$T(L)=\mathrm{Sym}(L)/(v^5:v\in L)$.
Write $P_B$ for the product of a list $B$ and
$I_B$ for the ideal generated by the fourth powers
of its members in this ring. Say that $B$ satisfies
$D(t)$ if the annihilator of $P_B$ agrees with $I_B$
in all degrees at most $t$. For a blocking list $M$ it is necessary
that $P_M=0$ in $T(V)$. Indeed any surviving monomial
persists in the highest degree upon reduction by
$X_i^5=X_i$. Univariate interpolation in turn gives
a nonzero evaluation. The inclusion of $I_B$
is automatic. This property is unchanged on adjoining
independent variables to the ambient space, by expansion
in their powers.

Here is the consequence of the independent-face resolution
used in \cite[Section~5]{Res}. Suppose $B$ has girth
at least five and fails $D(t)$ in degree $t$, where
$0\le t\le5$, and every proper sublist satisfies $D(t)$.
Put $m=|B|$. For \emph{every} $i\in B$ there are
integers $q\ge1$, $0\le h\le q$ and a subspace $S$ containing
$i$ spanned by labels of $B$, of dimension $a$, such that
\begin{equation}\label{degpivot}
 \begin{gathered}
 a\le1+2q+h,\qquad |B(S)|\ge a+h,\\
 \#\{\text{nonzero directions of } B\bmod S\}
                  \le m+t-5-5q-h .
 \end{gathered}
\end{equation}
In particular $m-\rk B\ge4+3q-t$.

Indeed take $f$ of degree $t$ in the annihilator
outside $I_B$. In a basis starting with $i$,
\[
             fP_{B-i}=i^4g,\qquad
 g\in T(L/\spn i)_{m+t-5}.
\]
Here and below the factor after $i^4$ can be lifted
arbitrarily. We have $g\ne0$ by minimality. Every
projected label separately divides $g$, by choosing
a complement to $i$ containing the corresponding label.
The projection $B/i$ has distinct nonzero directions.
If $g$ lifts to an ordinary polynomial divisible by
all these linear forms it is a multiple of their product.
The multiplier has degree $t-4$. Subtracting $i^4$
times a lift of this multiplier from $f$ contradicts
minimality, with negative degree interpreted as zero.
The resolution of \cite[Section~3]{WP} thus gives
\[
              H^q_{m+t-5-5q,q}(B/i)\ne0
                       \qquad\text{for some }q\ge1 .
\]
We use the notation of \cite[Section~5]{Polar}, with
cohomological degree above and polynomial and exterior
degrees below. As in \cite[Section~5]{Res}, vanishing of
all the displayed groups would successively kill the
obstructions to lifting in degree zero. The pivot bound
of \cite{WP} gives \eqref{degpivot}. Comparing with
$\rk B-a$ gives the nullity bound. Restoring omitted
labels of a longer list increases the right side of
the direction bound by at most the number restored,
so we may also use that bound with the longer length.

For $q=1$, assume the list has slack at least three in
ranks three through five. For $a\le2$ the only losses
of directions are the $a$ labels themselves, by girth,
which cannot suffice. At $a=3$ there are three inside
labels and $h=0$. At $a=4$ there are five and $h=1$.
Each outside group has size at most two by slack one
rank higher. Thus we can select the inside labels and
exactly $7-t$ pairs for $a=3$, or $6-t$ pairs for $a=4$.
In either case there are
\begin{equation}\label{smallsets}
        17-2t\text{ labels in rank at most }10-t
                       \text{ including }i .
\end{equation}
At equality in rank, the representatives of the pairs
are independent modulo $S$. In a generator matrix
for the relations each pair therefore gives two
proportional nonzero columns, and these doubled
directions are independent. In fact the coefficient
of one member in each pair can be prescribed
independently, using the inside labels for the corrections.

\section{Short projections in rank twelve}\label{early}

Suppose $M\in\mathcal C_3(12)$, so there are twenty-seven
labels, with nonnegative proper slack.

\begin{lemma}\label{pre}
The girth is at least five and $d_1\ge8,d_2\ge11$.
The proper slack is at least two from rank two on
and at least three in ranks three to five.
Moreover $d_4\ge15$.
\end{lemma}
\begin{proof}
Through the weight-seven contraction this is the
rank-twelve observation following Lemma~8.1 in
\cite{Polar}, including the bounds in its proof.
We give the remaining details. In the argument for
$d_2\ge11$ in \cite[Section~2]{Polar}, equality at
ten in the Griesmer bound now leaves seventeen
inactive labels in a ten-space. Merging one pair
and adding the coefficient label gives eighteen
labels in rank nine with proper surplus at most one.
Merging two pairs gives seventeen in rank eight with
proper surplus at most two, equality impossible in
dimension two since this would require six in a
four-space. These are within the same surplus tests.
The incidence proof with five pair differences in
\cite[Section~3.2]{Fibr} applies. In particular,
if the differences have rank two and their span
contains a mark, the five pairs and mark have rank
at least seven by slack two.

Suppose $N=d_4<15$. Then $N=13$ or $14$ by strict
increase. In a four-dimensional projection on these
$N$ positions the plane bound is $N-8$ and line bound
$N-11$. The original active positions have rank at
least $N-5$. For thirteen this follows by slack two
in rank seven. For fourteen, a rank of at most eight
would leave at most thirteen for a four-dimensional
support. The coefficient tests in
\cite[Lemma~2.2 and proof]{Polar} are therefore unchanged.
The inactive witnesses span by $\E(21)$, since an
additional arbitrary nonzero label can be imposed
in the eight-space. The constant tests must vanish
and the first derivatives are original relations.
Their matrix has rank at least six by the calculation
there, but the relation space has dimension at most
five.
\end{proof}

\subsection{Quadratic and cubic multiplication}

In particular an eight-space contains at most twelve
labels. We show that any sublist of nullity at most
six satisfies $D(2)$, and any of nullity at most four
satisfies $D(3)$. Suppose otherwise and take a minimal
failure, first by degree $t$ and then by size.
The nullity bound after \eqref{degpivot} gives $q=1$.
For $t\le2$ the selected pairs give thirteen labels
in rank at most eight, using just the pairs required
for $t=2$. For $t=3$ there are eleven in rank seven,
with three independent doubled columns in a four-row
relation generator. The rank is exact since nullity
is at most four. The rest of the minimal sublist
consists of independent new variables, so it suffices
to prove $D(3)$ on these eleven.

Each plane of the relation generator contains at
most six columns by girth. Take the three doubled
directions as the first three coordinate points.
The other five columns are affine points, with at
most two on each level of each coordinate, since each level plane contains two of the doubled
directions at infinity. Translate one point to
the origin. As in \cite[Section~5]{Res}, eliminating
one copy of each doubled column and the origin gives
a basis $X_1,X_2,X_3,Y_1,\ldots,Y_4$ and four extra
labels, up to signs,
\[
 X_i+A_i \quad(1\le i\le3),\qquad Y=\sum_{j=1}^4Y_j .
\]
Here $A_i$ is the linear form whose four coefficients
are the $i$th entries of the remaining affine points.
It has at least three nonzero coefficients and they
cannot all be equal if all four are nonzero.

After taking out the basis product we work modulo
fourth powers of the variables. Multiplication by $Y$
is injective in degrees through three in the $Y_j$.
Indeed a linear combination of their fourth powers
divisible by $Y$ is zero, by setting
$Y_4=-Y_1-Y_2-Y_3$ and comparing a mixed coefficient.
Suppose a polynomial of degree at most three is killed
by the product of the four extra labels. It suffices
to treat cubics, as a nonzero polynomial homogeneous
of lower degree can be multiplied to a nonzero cubic.
Subtract multiples of
\[
              X_i^3-X_i^2A_i+X_iA_i^2-A_i^3
\]
to remove its pure $X_i^3$ terms. The products of
these three cubics with the four extra labels have
total $X$-degree at most two, since pairing the
corresponding factors gives $-A_i^4$.
If the remainder is nonzero, its component of highest
$X$-degree survives multiplication by $X_1X_2X_3Y$,
contradicting cancellation. In the resulting combination
of the three products, the coefficient of $X_j X_k$
for $\{i,j,k\}=\{1,2,3\}$ isolates the $i$th scalar
times $-A_i^4 Y$. This is nonzero for nonzero scalar.
If $A_i$ misses a variable, take that variable from
$Y$ and a mixed term of $A_i^4$. Otherwise for unequal
coefficients $b,c$ the coefficient of the corresponding
monomial of exponents $3,2$ is $b^2 c(c-b)$. This
proves the claims.

\subsection{Testing the shift space}

\begin{proposition}\label{d3}
We have $d_3\ge15$.
\end{proposition}
\begin{proof}
Suppose $N=d_3$ is $12,13$ or $14$. The inactive
$27-N$ labels span the nine-dimensional kernel, by
$d_4\ge15$. Their nullity is $18-N$. As in
\cite[Lemma~2.1]{Polar}, project the active positions
to nonzero forms $Y_i$ in three variables. Let $U$
be their evaluation code in $\F_5^N$ and $W$ the
code of evaluations of the original active labels.
In the projective plane each point weighs at most
$N-11$, each line at most $N-8$. The codimension of
$W$ is at most four. For $N=12$, twelve labels in
a seven-space would leave fifteen for a five-dimensional
support, which requires at least sixteen. For $N=13$
use the bound on an eight-space. For $N=14$, fourteen
in rank nine would contradict minimality of $N$.

For every monomial $a$ of degree $12-N+j\ge0$ set
\[
   F_{j,a}(w)=[Z^j]\sum_{u\in\PG(2,5)} a(u)
                 \prod_{i=1}^N(Y_i(u)+Z w_i).
\]
By the shift lemma just cited and the preceding
multiplication argument these forms vanish identically
on $W$ in the following ranges.
\begin{center}
\begin{tabular}{cccc}
\toprule
$N$&12&13&14\\
\midrule
$j$&$0,1,2$&$1,2$&$2,3$\\
\bottomrule
\end{tabular}
\end{center}
In particular every linear row, or row obtained by
fixing all but one slot of a polarized form at words
of $W$, is a relation on the original active labels.
Any nonzero combination of these rows has weight at
least five. We test for a subspace of codimension
four in $\F_5^N$ contained in $W$ and containing $U$.

The enumeration in \texttt{frames.h} uses
\cite[Section~3.3]{Polar} without the compatibility
test there. There is a quadrangle since a line and
one point together have insufficient weight. The
support has at least five points since
$4(N-11)<N$. Send a quadrangle to the three coordinate
points and their sum. Generate the remaining distinct
points in increasing order, marking all images of
the support under normalization of every ordered
quadrangle. Add multiplicities in increasing index
order, retaining a least choice under the stabilizer
of the support. There are at most three copies per point.
Use the line and point bounds throughout, with the
largest length for the initial support enumeration.

For each candidate \texttt{planes.cpp} calculates the
forms by the displayed projective sums and applies
the branching proof of \cite[Section~3.4]{Polar}.
For clarity, start the required subspace $X$ at $U$
and the required relations $Y'$ with the linear tests.
A nonzero constant rejects immediately. Use all
bilinear forms from the quadratic tests and from
contracting each cubic with a basis of $X$. Evaluating
these bilinear forms in one slot at $X$ enlarges $Y'$.
Require $X\subseteq(Y')^\perp$, the two dimension bounds
and the stated girth on all nonzero members of $Y'$.

Inside $(Y')^\perp$ the desired space has codimension
$b=4-\dim Y'$. Each bilinear form restricted there has
rank $l\le2b$, with square determinant on the nonsingular
part at equality. In its radical we need an intersection
of codimension at most $b-\lceil l/2\rceil$, by the
dimension bound for a totally isotropic subspace in the
nonsingular quotient. For this radical, or the whole
ambient space with bound $b$, choose a basis of a
complement of the part already in $X$. If its size
exceeds the corresponding bound $j$, the first $j+1$
vectors span a space containing a new projective point
of the desired space. Try every such point, or include
the entire complement when $j=0$. One may select the
smallest applicable bound. The dimension of $X$ strictly
increases at each step. No candidate reaches the required
dimension with all tests passed.

\begin{center}
\begin{tabular}{rrrr}
\toprule
$N$&Lists&Search calls&Survivors\\
\midrule
12&207&53&0\\
13&15135&15989&0\\
14&129016&145476&0\\
\bottomrule
\end{tabular}
\end{center}
The call count excludes failures of the initial constant
test. This proves the proposition.
\end{proof}

\begin{corollary}\label{pencil}
Proper slack is at least three from rank three on,
and at least four in rank seven. We have $d_2\ge12$.
\end{corollary}
\begin{proof}
A nine-space contains at most twelve labels, so a
subspace of rank $r\le9$ contains at most $r+3$
by extending it to a nine-space. Use Lemma~\ref{pre}
in the remaining ranks. For $d_2$ apply the
support-eleven exclusions of \cite[Section~3]{Fibr}
as in \cite[Lemma~3.1]{Polar}. Here there are sixteen
inactive labels in a ten-space. Identifying a triple,
or two pairs, with the coefficient label gives
seventeen labels in rank eight, with proper surplus
at most one for the triple, and at most two for
two pairs. The exceptional two-dimensional case for
two pairs is unchanged. It still requires five marks
and the coefficient in a four-space, giving nine
labels in dimension six after adjoining the pairs.
For a triple and a pair without the coefficient,
there are sixteen labels in rank seven or eight,
with proper surplus at most two and equality in
dimension two impossible by the bound on seven-spaces.
Thus the same merger tests apply. The incidence counts
there need only girth five, slack three and the bound
in rank seven. In particular the active rank is at
least eight and the span of the eleven active positions
is proper.
\end{proof}

\section{Products on two subspaces}\label{joins}

Two ways of joining lists will be useful.
Suppose the list $B$ lies in $X$ and the projection
of a second list $C$ to the quotient by $X$ is $\bar C$.
If $B$ and $\bar C$ satisfy $D(t)$, then $B\cup C$
satisfies $D(t)$, with union understood as concatenation.
Indeed take a complement to $X$ and compare highest
degree in the complementary variables in $fP_BP_C=0$.
The component of $f$ of highest such degree is killed
by $P_BP_{\bar C}$. By the kernel rule for tensor
products it lies in the sum of the two fourth-power
ideals. Subtract elements of $I_{B\cup C}$ with this
leading component, lifting $\bar C$ by $C$, and descend
in degree.

\begin{lemma}\label{glue}
Suppose $B$ and $C$ satisfy $D(5)$ and their spans
meet in a line $\spn z$ of vector dimension one.
Suppose the images of both lists modulo $z$ satisfy
$D(4)$. Then $B\cup C$ satisfies $D(5)$.
\end{lemma}
\begin{proof}
Write the two spans as $X\oplus\spn z$ and
$Y\oplus\spn z$ respectively. The preceding argument
gives $D(4)$. Suppose $fP_BP_C=0$ for a quintic $f$.
In $P_C$ choose a monomial in $Y$ alone with nonzero
coefficient. It exists by $D(4)$ modulo $z$ in
degree zero. Extract the coefficient of this $Y$-monomial
in $fP_C$, dividing by the chosen nonzero scalar.
The result in $T(X\oplus\spn z)$ is killed by $P_B$,
and at $z=0$ it agrees with $f(X,0,0)$ in the order
$X,Y,z$. Indeed any contribution from a term of $f$
of positive $Y$-degree has a positive power of $z$
from $P_C$. By $D(5)$ for $B$ we may subtract this
quintic from $f$, killing its pure $X$ part. Likewise
we can kill the pure $Y$ part.

Now compare lowest degree in $z$ in the remaining
product. For each bidegree in $X,Y$, the coefficient
of this lowest power in $f$ is killed by the product
modulo $z$. Both degrees are at most four, initially
because the pure terms were removed and afterwards
because a positive power of $z$ occurs. The tensor
product rule and $D(4)$ modulo $z$ let us remove this
coefficient by an element of $I_{B\cup C}$ divisible
by that power of $z$. Iteration proves the result.
\end{proof}

\subsection{Separation and support}

Suppose a list $A$ has girth at least five and slack
at least three in all ranks at least three, including
its full rank when applicable. Then
\begin{equation}\label{separation}
        \sum_{v\in A}v^3 L_v=0,\quad L_v\in L
              \quad\Longrightarrow\quad L_v=0\text{ for all }v .
\end{equation}
For fixed $v$, any nonempty subset of other labels of
rank $j$ modulo $v$ has at most $2j-1$ members, by
slack for $j\ge2$ and girth for $j=1$. If $L_v$ is
independent of $v$, partition the others into a set
independent modulo $v,L_v$ and one independent modulo
$v$. This follows by matroid union \cite{Ed}, since the
sum of the two ranks on that subset is at least $2j-1$.
Choose functionals $u,w$ killing their respective
sets and taking value one on $v$. Apply the four
derivatives in directions $u,u,w,w$ to the relation.
All other terms disappear and we obtain
$2\cdot 3!(u(L_v)+w(L_v))=0$, although $u(L_v)$ is
arbitrary. If $L_v$ is proportional to $v$, use instead
two sets independent modulo $v$ and the same calculation
forces zero.

Consequently for $R\le L$, if $f\in T(R)$ is homogeneous
of degree four or five and belongs to $I_A$ in $T(L)$,
then it vanishes on projection modulo the span of $A(R)$.
For degree five write $f=\sum v^4 L_v$ and differentiate
along any functional $u$ killing $R$. Differentiation
is defined in the truncated ring. By \eqref{separation},
\[
                4u(v)L_v+u(L_v)v=0\quad(v\in A).
\]
Thus terms at $v\notin R$ are multiples of $v^5$ and
vanish. In degree four the same argument uses independence
of the cubes, also a consequence of \eqref{separation}
by multiplication with a nonzero linear form.

\section{Nineteen and eighteen inactive labels}\label{ann}

We continue to assume that $M\in\mathcal C_3(12)$.
We now have $d_1\ge8,d_2\ge12,d_3\ge15$. In particular
any nine-space contains at most twelve labels. Every set
of nullity at least four has at least fourteen labels,
by adjoining labels if necessary to reach rank nine.
Every set of nullity at least six has at least seventeen
labels since a ten-space contains at most fifteen.

\begin{lemma}\label{twoann}
Let $A$ be the nineteen or eighteen labels in a hyperplane
complementary to the support of an evaluation word of
weight eight or nine respectively. Then $A$ satisfies
$D(4)$ in the first case and $D(5)$ in the second.
\end{lemma}
\begin{proof}
The list $A$ spans the hyperplane by $d_2$. Its first
two weights are at least $4,7$ in the first case and
$3,6$ in the second, by adjoining the given word to a
lift. Take the least degree $t$ giving a failure on
some sublist, and then a minimal such sublist $B$.
Apply \eqref{degpivot}, restoring the other labels of
$A$ in the direction bound. Since $|A|+t\le23$ and
$|A|-\rk A=|A|-11$, the nullity bound gives $q\le2$.

If $q=2$ there are at most $8-h$ directions in
rank $k=11-a\ge6-h$, in total weight at most
$|A|-a-h$. Write $c$ for the number of directions
minus $k$, so $c\le2$. The lightest $c+2$ directions
weigh at least $7$ or $6$ respectively, since one
can kill all the others and retain a pencil. Each
of the remaining $k-2$ weighs at least two. Consequently
\[
              |A|-12+2(k-2)\le |A|-a-h ,
\]
which gives $a\ge6+h$, contradicting $a\le5+h$.

At $q=1$, \eqref{smallsets} and the bounds on nine- and ten-spaces
exclude $t\le3$. For $t=3$ this would give eleven labels
in a seven-space. For $t=2$ it gives thirteen in rank
eight, for $t=1$ fifteen in rank nine, and for $t=0$
seventeen in rank ten.

For $t=4$ each member of $B$ thus lies in a set of
nine labels of rank six with two independent doubled
columns in the relation generator. The rank follows by
slack three. Each such set satisfies $D(4)$ by
\cite[Section~5]{Res} and \cite[Section~3]{Polar}.
Two different such sets intersect in at most one label.
Indeed their three-dimensional spaces of relations cannot
agree since neither has a coloop. If their intersection
has relation dimension two, it uses at least seven
positions by girth and slack three. If it has relation
dimension one, it uses at least five. In either case
their union has nullity at least four and size below
fourteen. With zero intersection of relation spaces
the union has nullity at least six and so at least
seventeen positions. Thus at most two sets are possible,
since three would need at least twenty-four positions.

In the two-set case, $B$ consists of their union and
spans the hyperplane by the bound on ten-spaces.
Project away from the first set, discarding its labels.
The remaining list in rank five, of length eight or
nine, has girth at least five. Indeed a dependence on
at most four of the remaining labels together with
the first set gives nullity at least four on at most
thirteen positions. The minimum weight is at least $|B|-15$, by
lifting to the hyperplane and using the ten-space
bound. The rank-five tests below apply in both lengths.
The first joining argument of Section~\ref{joins}
now proves $D(4)$, a contradiction.

For $t=5$ each label belongs to a set of seven in rank
five. Two such sets are either disjoint or meet in five
positions and have union of rank six. In fact each
supports two relations and has no coloop. If they meet,
the union has at most thirteen labels, so the intersection
supports a relation and has size at least five. The
union has nullity at least three and thus has size at
least nine by the slack in ranks through five. This
proves the assertion. The union has two independent
doubled columns in a generator of its relations.
The two coordinates off either seven-set have proportional
coefficient maps since the relations supported on that
set have codimension one. The maps are nonzero by the
absence of coloops, with distinct kernels for the
two pairs.

Any further seven-set meeting this union meets both
sets in at least five positions unless it equals one
of them. It is contained in the union, since a new
position would give an additional relation on at most
eleven positions. Thus $B$ is a disjoint union of pieces
of sizes seven or nine, and there are at most two.
Each satisfies $D(5)$ by the computations below.
For two sevens the sum is direct since fourteen labels
have rank at least ten. For seven and nine it is direct
since sixteen have rank at least eleven. For two nines
the intersection of the spans is a line of vector
dimension one. Projection of either modulo that line is
equivalent on the piece to projection away from the
other. The nine-label test in rank five applies as
before. Lemma~\ref{glue} gives the contradiction in
this last case.
\end{proof}

\subsection{Small multiplication tests}\label{base}

Here are the tests in \texttt{products.cpp}. The first
two numbers in each row give the length and rank. In
the last row we require the two independent doubled
columns in the relation matrix. In rank five and
lengths eight and nine the evaluation distances must
be at least two and three respectively. Girth is at least five throughout. In the first row
there is no coloop by slack three in rank four.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
Length&Rank&Visits&Degree four&Degree five\\
\midrule
7&5&70&63&93\\
8&5&16&62&\\
9&5&134&61&\\
9&6&74&117&201\\
\bottomrule
\end{tabular}
\end{center}
A generator of the relation space has no zero column
in the lists used here, since no label is a coloop.
Any hyperplane contains at most the length minus
five of its columns. At length seven the columns
are on a projective line, with multiplicity at
most two. Send a pair to the coordinate points and
enumerate all remaining multisets. At length eight
these are plane configurations with no four on a
line. At most one point is doubled and none tripled.
A frame exists since there are at least seven points
and no four collinear. Normalize a quadrangle and
use the plane enumeration of \cite[Section~3]{Polar}.

For length nine and rank five the relation generator
has nine distinct projective columns in rank four
since a dependence of its columns is an evaluation
word. At most four lie in a plane. There is a
projective frame, that is, five points with any four
independent. Otherwise relative to a basis every
other point has support two or three. Each line has
at most three points. If there is no support of size
three, two incident edges of the basis tetrahedron
each have an additional point. These and the two
noncommon vertices form a quadrangle, also obtained
immediately with support three. Normalize the points
outside this plane to have the same image modulo it.
The direction of each pair difference must be on a
joining line of every triple of the quadrangle, or
the triple and that pair give a frame. Such a direction
is one of the three diagonal points, since the four
sides and two other joins meet only at vertices and
diagonals, and a vertex fails the condition. These
diagonals are independent in characteristic five.
Three noncollinear outside points give three distinct
dependent directions, impossible. Send a frame to
the coordinate points and their sum. Enumerate the
other four in increasing order with the plane bound,
marking all images of each list under normalization
of every ordered frame. For the last row mark two independent
doubled directions, allowing further repetitions,
and use the affine enumeration of
\cite[Section~5]{Res}.

Eliminate a basis of columns in the relation generator
to express the corresponding extra labels in terms
of a basis of the list. After allowing for the
product of these basis variables use exponents at most
three. Multiply the resulting monomials of each degree
up to the last degree shown by all extra labels.
The table gives the ranks in degrees four and five.
In every degree the kernel dimension equals the rank
computed separately for the span of the fourth powers
of the extra labels times monomials of complementary
degree in this same box. This proves the required
annihilator assertions. In particular the rank-five
calculation at length nine is used only through
degree four.

\section{Excluding words of weights eight and nine}\label{short}

\begin{lemma}\label{box}
Let $N=8$ or $9$. In a subspace of $\F_5^N$ of
dimension at least $N-3$ containing the all-ones vector,
the elementary symmetric polynomial $e_{N-4}$ in the
coordinate forms is nonzero modulo fifth powers.
\end{lemma}
\begin{proof}
Restrict to dimension $N-3$ still containing the
all-ones vector. Write a generator in systematic
form $[\,1_{N-3}\mid B\,]$, with an identity block
on the left. Each of the three columns of $B$ sums
to one. Suppose the stated vanishing holds.

For $N=9$ any two rows must miss a common column
of $B$. Otherwise restriction to their span gives
the product of five nonzero binary linear forms.
It includes both variables as factors, so no pure
fifth powers occur. No row uses two columns as one
could take another row hitting the remaining column.
A row using all three is also impossible. Thus every
nonzero row of $B$ is supported on one column.
Choose three rows hitting the three columns. On them
the six nonzero forms are
\[
           X,bX,\quad Y,cY,\quad Z,dZ .
\]
The coefficient of $XY^2Z^2$ gives $(1+b)cd=0$,
so $b=-1$. Every nonzero entry is therefore $-1$.
Each column needs at least four such entries to sum
to one, impossible.

For $N=8$ there is no truncation in degree four.
Any two rows together using exactly two columns of
$B$ give a product of four nonzero forms, impossible.
If they use all three, the elementary symmetric
polynomial of degree four in the five nonzero forms
can vanish only if every occurring direction occurs
at least twice. Indeed divide by the product and
collect reciprocals by direction. Reciprocals of
nonproportional forms are linearly independent,
as seen by clearing denominators and reducing
modulo each form. Thus there are just the two
coordinate directions and the two rows have
disjoint support on $B$. A row using all three
is then impossible as the other coordinate would
occur only once. A row using two would have to be
the only row on those two columns, so its two
entries are one. Its coordinate direction would
give three identical reciprocals, which do not
sum to zero. Finally if each row uses at most one
column, two rows together can be chosen to use
exactly two, again impossible.
\end{proof}

\begin{proposition}\label{ten}
A list in $\mathcal C_3(12)$ has $d_1\ge10$.
\end{proposition}
\begin{proof}
Suppose a word of weight $N=8$ or $9$ occurs. Keep
the notation $A$ of Lemma~\ref{twoann}, with ambient
hyperplane $L$. Rescale the active labels to value
one and write them as $Y+x_i$ with $x_i\in L$
and $Y$ one of the active labels. Put $R=\spn{x_i}$.
Their span has dimension $s=1+\dim R$, between
six and $N$ by the rank-five bound.
Extracting the coefficient of $Y^4$ in $P_M=0$ gives
\[
                   P_A e_{N-4}(x)=0 .
\]
By Lemma~\ref{twoann} and Section~\ref{joins} the
second factor vanishes on projection modulo the
span of $A(R)$. There are at most $s+3-N$ such
labels, since the active span can be extended
to a nine-space containing at most twelve labels.

Thus evaluations on the active positions killing
$A(R)$ have dimension at least $N-3$. They include
the all-ones vector. Adding a common variable $Y$
to the $x_i$ does not change $e_{N-4}$ modulo fifth
powers. Indeed the coefficient multiplying $Y^j
e_{N-4-j}(x)$ is $\binom{4+j}j$, zero for
$1\le j\le4$, and higher powers vanish. The vanishing
just proved therefore contradicts Lemma~\ref{box}.
\end{proof}

\section{Four directions in rank two}\label{last}

\begin{theorem}\label{rank12}
There is no list in $\mathcal C_3(12)$.
\end{theorem}
\begin{proof}
Take a minimal vanishing subproduct as in
\cite[Section~7]{Polar}, of length $m_0$. The
independent-face resolution at a root gives nonzero
$H^q_{m_0-5-5q,q}$ on the other factors projected
from the root, for some $0\le q\le4$. At $q=4$ we have
$m_0\ge25$, so these factors with the root span the
whole space by $d_1\ge10$. The projected rank is
eleven, exceeding $4+2+4$, impossible by
\cite[Lemma~2.1]{Crit}.

Use the weighted pivot bound as in \cite[Section~7]{Polar}.
Restoring omitted factors, we get a subspace $S$ of
dimension $1\le a\le1+2q+h$ containing at least $a+h$
labels, $0\le h\le q$. In the quotient of rank $k=12-a$
there are $k+c\le22-5q-h$ directions, with positive
weights $p_i$ in increasing order and total weight
$w\le k+15-h$. For $q\le1$ we use the contraction
in that section. In ranks one and two girth forbids
any mergers. In ranks three and four we have a basis
of three or a circuit of five, respectively, with at
least seven or six outside pairs. The local witness
merging two pairs gives a list of surplus three in
rank ten or nine. For clarity, contract the kernel
of the local witness, keep one copy of the local
point and make the two mergers. The proper surplus
bounds are again $2a-1-|M(S)|-\delta(F)$ for a proper
preimage $F$ containing $S$, and
$2a-|M(S)|-\delta(F+S)$ if $F$ misses part of $S$
and $F+S$ is proper. Both are at most one. If
$F+S$ is full the bound is $2a+3-d_1\le1$.
The earlier recognition and surplus-three exclusions
apply.

For $q=2$ we have $k\ge7-h\ge5$ and $c\le5$.
The lightest $c+1$ weigh at least ten, and the
lightest $c+2$ weigh at least twelve, by killing
all remaining directions in each case. Thus
\[
         2k+8\le12+2(k-2)\le w\le k+15-h .
\]
Equality holds throughout. Consequently $p_{c+2}=2$,
and either $c=4$ and all weights are two, or $c=5$
and precisely two of them are one, all others two.
Consider the first $c+5$ directions. Represent the evaluations as the
kernel of $c$ check equations on the $k+c$ positions.
The first $c-2$ check columns and some two of the next
seven have a dependence, by projecting the latter
to dimension two if the former are independent.
Its support has weight at most eight.

For $q=3$ we have $k\ge5-h\ge2$ and $c\le2$.
If $c\le1$ we need at least $5(k+1)$ positions,
more than $k+15-h$. For $c=2$ the first three
weigh at least ten, so
\[
           10+4(k-1)\le k+15-h .
\]
This forces $h=3$, $k=2$ and $w=14$. No weight
can exceed four, leaving just $2444$ and $3344$.

\subsection*{The last contraction}
We spell out the bookkeeping as in
\cite[Section~10]{Polar}. The rank gain after the
root is nine, the maximum. There are three exterior
contractions and three triangle shifts, the latter
each using two dimensions, a unit of cohomological
degree and a unit of polynomial degree. Indeed the
three shifts each cost at least one cohomological
degree, with equality only for a triangle. The four final directions exhaust the remaining
polynomial budget. Every omitted factor would therefore
have to supply a new direction of its own, impossible
since none is a singleton.

We choose a sequence making no payments before the
last contraction, as in \cite[Section~2]{Piv}. In
a simple state keep track of how many original labels
each point represents. There is no parallel contraction,
so free simplification is available. The contracted
space must contain exactly $27-14=13$ labels, already
accounted for by the root, three exterior steps and
three triangles. No point of multiplicity greater than
one can be absorbed. As long as a contraction remains,
a successful continuation exists, so some point has
weight one. Prescribe such a point as pivot. Paying
for it would require a singleton final direction.
Indeed a different representative on that same final
direction would need its own payment, contradicting
equality. Thus a contraction succeeds. This argument
applies also in the state immediately preceding the
last contraction.

If the last step is exterior we have $H^0_{4,1}\ne0$
in rank three with at most fifteen labels. If it is a
triangle we have $H^1_5\ne0$ on a simple list with
weights in rank four, of total weight at most seventeen,
and a nonzero residue on the line $T$ of the triangle.
In either case projecting from the center or line in
question leaves fourteen labels. In fact every projection
to rank two of weight at most fourteen with at most
four directions has exactly these counts, since
$w\le4(w-10)$, and three directions would require
$w\ge15$.

In the exterior case take a nonzero vector of quartics
representing the class. At each labelled point $P$
reduction modulo $P$ in both factors is zero.
Call $P$ good if reduction in the polynomial alone
is nonzero. More than four points occur, since any two
points weigh at most five and total weight is fifteen.
So there is a good point. At such a point the reduction
is $P$ times a quartic divisible by every projected
direction, by further reduction modulo each other point.
The point therefore has weight one and sees precisely
four directions. All members of a group with at least
two distinct points are good. Indeed first divide out
all bad points in the polynomial factor. At a good
center this leaves a polynomial of degree four less
the number removed, still divisible after reduction
by all directions to good points. Every bad point
must thus supply a separate new direction. Since every
point weighs at most $15-d_2\le3$, any group of weight
four consists of four good points. Together with
the center they give five distinct points on a line.
A member of another group of weight four is good and
sees those five separately, a contradiction.

In the triangle case every triangle with nonzero
residue has weight exactly three on its line.
Indeed its residue is divisible by all projected
directions by \cite[Lemma~5.1]{Polar}, and the
residue has degree four. The preceding counts apply.
In particular the residue on $T$ is a nonzero multiple
of the product of all four directions. Choose a group
of weight four and take its plane with $T$. Extract
the coefficient of degree three in a complementary
variable, as in \cite[Section~6.1]{Polar}. This
gives a compatible quadratic family on the plane with
nonzero residue on $T$, since the other three factors
have nonzero complementary coordinate. Each nonzero
triangle residue in the extracted family also comes
from a nonzero original residue, as the coefficient
extractions commute.

Every point has weight at most $17-d_3\le2$. Thus
the chosen group has at least two distinct points.
Take these with two of the three on $T$ avoiding
the intersection with their join, making a quadrangle.
By the quadratic calculation of \cite[Section~6.1]{Polar},
after normalization on the quadrangle there are one
or two nonzero diagonals. With one the support is on
two lines through that diagonal, each with a nonzero
triangle residue. One is $T$ and the other has weight
at least five. With two diagonals there are six points
at the intersections of four lines, each bearing a
triangle of nonzero residue. In particular all six
points have weight one, impossible since the plane
has weight seven. These contradictions exhaust the
last steps.
\end{proof}

\section{A critical group and restrictions to smaller lists}\label{criticalgroup}

We will use only a minimum evaluation weight of eight
and a minimum pencil support of twelve in this section.
They pass to projections when zero images are discarded.
Weights count the original labels having a given
nonzero image direction. When simplifying freely to
one point keep the entire weight for the geometric bounds,
using exponent one in the cohomology.

We recall some details from \cite[Sections~5--6]{Polar}.
For an ordered list in $L$, $H^e_{d,x}$ uses cochains
on independent labelled faces of size $e$ with values
in $\mathrm{Sym}^d(L/F)\otimes\bigwedge^x(L/F)$, writing
$F$ for the span of a face. The differential adds a
label by restriction with the simplicial signs.
Write $H^e_d=H^e_{d,0}$. The rank bound is
$e+d+x\ge\rk L$ for nonvanishing on a spanning list.
At equality one can contract an exterior label when
$x>0$, preserving nonvanishing and decreasing both
rank and $x$ by one \cite[Theorem~2.2]{Crit}.

Here are the rules we use at equality with $x=0$.
If $e>0$, simplify parallel copies, unless contracting
a parallel pair gives nonzero $H^{e-1}_d$ in rank
one lower. At a simple list we may prescribe any
noncoloop $i$. A paid deletion is below the rank
bound. Thus at least one of the following holds,
using a minimal independent support of size $s\ge2$
expressing $i$, and contracting its span.
\begin{enumerate}
\item $H^{e-s}_d\ne0$ on the projection.
\item A shift gives a nonzero component in
$H^{e+1-s}_{d-1}$ on the projection.
\end{enumerate}
We use the second alternative for a given nonzero
class whenever all groups in the first alternative
vanish. In particular a shift at $s=e+1$ gives
a nonzero polynomial invariant on the circuit of
size $e+2$, for $e=1,2$ as in \cite[Lemma~5.1]{Polar}.
It is divisible by every distinct direction off
the circuit span in the quotient. This invariant
depends only on the cochain on the circuit and the
ambient space. It is therefore unchanged by restriction
to any smaller list retaining the circuit.

We also need naturality for the shift at $e=s=2$.
Recall the kernel model at $i$, the subcomplex of
cochains on deletion of $i$ whose values vanish
after adjoining $i$ where possible. Its inclusion
by zero extension induces an isomorphism on
cohomology. Modulo the subcomplex on faces spanning
$i$, divide by $i$ and take the connecting map to
the latter subcomplex one polynomial degree lower.
Faces spanning $i$ split according to their unique
minimal support expressing $i$. On the component of
a pair spanning a line $T$ with $i$, the result is
a class in $H^1_{d-1}$ of the list projected modulo
$T$, retaining all nonzero images. This map commutes
up to face ordering with deleting labels outside
the three chosen points. Indeed restriction commutes
with both kernel models, division and the connecting
homomorphism, and retains the indicated summand
\cite[Section~2]{Crit}. Thus if this image stays
nonzero upon keeping certain outside labels, the
original class is nonzero even on those labels
together with the three.

\subsection{Quadratics in rank three}

We recall the following consequence of
\cite[Lemma~3.1]{Crit} and \cite[Section~6.1]{Polar}.
If $H^1_2\ne0$ in rank three with the stated support
bounds, there are at least sixteen labels. For
length at most eighteen we need the following details.

Any point has weight at most six, and no line and
one point cover the support. Thus there is a
quadrangle. A compatible family assigns a quadratic
modulo each point, agreeing modulo each independent
pair. Some choice of representatives in the
simplification carries a nonglobal family. Otherwise
changing the representative at one point could not
change the global quadratic, which is determined at
any three distinct other points by divisibility.
All assignments would be global together.

Normalize to zero on a quadrangle. The calculation
of \cite[Section~3.2]{Res} leaves the following
possibilities for a nonglobal family.
\begin{enumerate}
\item There is one nonzero diagonal point $O$. All
points lie on two lines through $O$, and $O$ with
any two other points on either line gives a nonzero
triangle invariant. Indeed after normalization only
$O$ has a nonzero value, a multiple of the product
of the two distinct directions modulo $O$. Each
line has at least two distinct points besides $O$.
The two parts off $O$ each have weight at least eight.
\item The six points are the intersections of four
lines, no three concurrent, with a nonzero triangle
invariant on each line. Counting the four lines of
weight at most $N-8$, where $N$ is the length, gives
$2N\le4(N-8)$.
\end{enumerate}
These alternatives give the lower bound. In the
second case every point sees at least three directions
to the others. In the first the same holds away from
$O$. At all such points the value cannot change
on using any other parallel representative. The
difference would be a quadratic divisible by at
least three distinct factors.

\subsection{The rank bound with no exterior factor}

\begin{proposition}\label{criticalvan}
For $e,j$ in the ranges
\[
 j\ge3,\ e\ge0;\qquad
 j=2,\ e\ge1;\qquad
 j=1,\ e\ge2 ,
\]
we have $H^e_{e+j}=0$ in rank $2e+j$ at length
$N\le3e+13+2j$ under the stated support bounds.
\end{proposition}
\begin{proof}
Induct on $e$ simultaneously. At $e=0$ the polynomial
must be divisible by every distinct direction. Thus
only a basis is possible and $N\ge8j>13+2j$.
At positive $e$, a parallel contraction replaces
$(e,j)$ by $(e-1,j+1)$ and costs at least two labels.
An unshifted support of size $s$ replaces them by
$(e-s,j+s)$ and costs at least $s+1$.
A shift of size $s$ gives $(e+1-s,j+s-2)$ and costs
at least $s+1$. Each preserves the length bound
with the new indices. After free simplification
there is a noncoloop pivot since a basis of points
would need $8(2e+j)$ labels. These observations
give the induction except at $(1,2)$ and $(2,1)$.

For $(1,2)$ the rank is four and $N\le20$. A nonzero
triangle invariant must occur. Each such triangle on
a line $T$ leaves just two directions modulo $T$, by
divisibility in degree two and rank. Each group has
weight at least eight, so $T$ weighs at most four.
Each point has weight at most $20-d_3\le7$, hence
each group splits into at least two points.
On the plane of $T$ and one group take the linear
coefficient in a complementary variable. As in
Section~\ref{last} the extracted quadratic family
has nonzero triangle invariant on $T$, and every
other triangle with nonzero invariant also lies on
a line of weight at most four. The quadrangle calculation
applies using two group points and two suitable
points on $T$. One nonzero diagonal puts the group
and a point of $T$ on a line of weight at most four.
With two nonzero diagonals the three points off $T$
have each pair of weight at most three. Neither permits
a group of weight eight.

For $(2,1)$ we have rank five and $N\le21$.
The parallel contraction and the first alternative
have already been excluded. Each point weighs at most
$N-d_4\le7$, so every point of the simplification
can be prescribed as pivot. Every successful shift
contracts either a triangle or a quadrangle. In the
first case there must be at least sixteen positions
outside its line by the rank-three result. In the
second at least sixteen are outside its plane since
two directions remain. Hence every point has weight
at most three.

We finish this case by considering a fixed nonzero
class on the simplified list.

\subsection*{Quadrangles}

Suppose there is a nonzero quadrangle invariant,
on $Q=\{q_1,q_2,q_3,q_4\}$ spanning a plane $T$.
The positions off $T$ form two groups $A,B$ of
weight at least eight each. Every plane carrying
a quadrangle with nonzero invariant has weight at
most five. Normalize each group to a common image
modulo $T$ and denote the spans of its differences
in $T$ by $D_A,D_B$.

Take distinct points $a,b$ in $A$ with difference
not proportional to any $q_i$. Restrict to $Q,a,b$
and one point from $B$. This still spans rank five
and carries a nonzero class by the invariant on $Q$.
Use $a$ as pivot. Deleting it still leaves full
rank. There is no triangle through it on this
restricted list. Thus only a shift on a quadrangle
is possible. This gives a nonzero invariant on
$a,b,q_i,q_j$ for some pair of vertices, also nonzero
on the full list. In particular
\begin{equation}\label{pairplane}
       a-b\in L_{ij}=\spn{q_i,q_j},\qquad
                       D_B\subseteq L_{ij}.
\end{equation}
Indeed modulo the new plane, the old plane contributes
one direction, and every point of $B$ is outside the
four-space of $T$ and $A$. All of $B$ must supply
only one further direction, so its normalized
differences lie in the intersection $L_{ij}$.

Both difference spaces have dimension at least two.
A group cannot be a single point. If all its points
are on an affine line parallel to a vertex, its
projective line including that vertex weighs at least
nine, exceeding $21-d_3\le8$. Otherwise in dimension
one the new plane just obtained contains the entire
group, also impossible. Moreover each group has a
difference not proportional to a vertex. Three
noncollinear points give three distinct dependent
difference directions, whereas any three vertices
are independent.

Apply \eqref{pairplane} in both orders. Each difference
space is a span of two vertices and the two spaces
are different, since otherwise a new plane would
again contain an entire group. All nonvertex differences
in either group lie in the intersection, a single
direction. Within its own difference space a group
thus uses at most three directions of differences.
A noncollinear set of this kind has just three points
in odd characteristic. Indeed take three as $0,u,v$.
A fourth on a side gives a new direction from the
opposite vertex. Off the sides it must be
$h(u-v)$, and looking from $u$ and $v$ forces both
$h=1$ and $h=-1$. But a pair with nonvertex difference
weighs at most three, by the new plane with two
vertices. The third point weighs at most three as
well. This contradicts weight eight.

\subsection*{Triangles}

There are therefore no nonzero quadrangle invariants.
The same applies on restrictions of this class.
A triangle with line $T$ gives a nonzero shift
component $\beta$ in $H^1_2$ in the quotient of
rank three. Use representatives giving one of the
two nonglobal quadratic configurations described
above.

Consider any triple there on a line with nonzero
triangle invariant. Retain its three representatives,
one on a point off their line, and the original
three points of $T$. The restriction in the
quotient is nonzero by the invariant, so this
seven-point restriction of our original class is
nonzero by naturality. It spans rank five, and
we can delete any of the three representatives
without losing rank. Prescribe one as pivot.
A quadrangle shift is excluded by the invariant,
and the first alternative would require a triangle
through the pivot. Thus a triangle through the
pivot must occur in any event. The only possibility
is that the three representatives themselves are
collinear. Indeed their images are distinct, and
the fourth representative has image off their line.

This proves actual collinearity for all the indicated
triples. At any projected point where the quadratic
value is fixed regardless of representative, the
same argument permits replacing its representative
alone. The other two members of its triple determine
a line projecting injectively, so this representative
is unique in the original simplification. In the
one-diagonal configuration fix a representative of
$O$ giving the nonzero family. All the other points
therefore lift to two lines meeting at that representative,
of combined weight off $O$ at least sixteen.
In the six-point configuration all six representatives
are unique. They too lie in a plane, since the first
two lifted lines intersect and each further line
meets them at distinct points. This puts at least
sixteen labels in a plane in either case, whereas
the bound is $N-d_2\le9$. This completes the
induction.
\end{proof}

\begin{corollary}\label{fivegone}
For a simple blocking list of length thirty-six in rank seventeen with
the same support bounds, the root resolution cannot
give $q=5$ or larger.
\end{corollary}
\begin{proof}
At $q\ge5$ the minimal vanishing subproduct has length
$m_0\ge30$, hence spans by distance eight. At the
root we must have $16\le m_0-5-3q$. Thus $q=5$,
$m_0=36$, at equality. Use five exterior contractions,
losing at least five further positions. This gives
$H^5_6\ne0$ in rank eleven and length at most thirty,
contrary to Proposition~\ref{criticalvan}.
\end{proof}

\section{Two surplus labels in rank seventeen}\label{rank17}

Suppose now that $M\in\mathcal C_2(17)$. We need the
support bounds of the last section and identification
tests to solve the remaining projections.

\begin{lemma}\label{support17}
The list has girth at least five and $d_1\ge8$,
$d_2\ge12$. Proper slack is at least three from
rank three on, and at least four in rank seven.
\end{lemma}
\begin{proof}
Apply \cite[Lemma~8.1]{Polar} with the rank changes
below. Recall that all the surplus-two tests through
rank sixteen and all the recognition tests for
surplus three in ranks five through twelve are now
available. The latter use Theorem~\ref{rank12} and
the recognition argument of \cite[Lemma~9.1]{Small}.
Each deletion is solvable by $\E(21)$. The contractions
of six labels in rank four, eight in rank five
and weight seven have ranks fifteen, fourteen and
fourteen respectively. For the remaining slack-two
spaces of rank at least six, codimension $k$ lies
between four and eleven by the Griesmer bound on
$2k+4$ positions. The single-axis contraction has
rank $k+1\le12$.

For eleven labels of rank seven, the twenty-five
outside labels span dimension $10+u$ with at most
$2u-8\le6$ coloops by slack three upon deleting the
coloops if any. Hence the same counts for the two
complementary evaluations apply. The two-axis
contraction now has rank twelve, and its exceptional
image with all outside labels but neither axis
has rank eleven. For the pencil tests at support
ten we have twenty-seven labels in rank fourteen
or twenty-six in rank thirteen. At eleven we
have twenty-six in rank thirteen or twenty-five
in rank twelve or thirteen. These are within the
same surplus tests, with the exceptional two-dimensional
case unchanged since there are no eleven in rank seven.
\end{proof}

As in \cite[Section~8.2]{Polar}, for a projection with
kernel $U$ of dimension $a$ group the outside labels
by direction and normalize to a common image in each
group. A mark is a label in $U$. Identifying members
of a group by a local witness killing their differences
decreases the number of forbidden values in the
correction on the quotient. The original support bounds
continue to use the unmodified group sizes.

\begin{lemma}\label{seventeenmerge}
For $a\le13$ one may identify any one pair or a
specified triple. Among any six groups of size two
one may identify two, and among ten one may identify
three if $a\le10$. For $a\le13$ one may also identify
a triple and a pair in different groups whenever
their differences span a space containing no mark.
\end{lemma}
\begin{proof}
As in \cite[Lemma~2.2]{Cubic} an unmarked span $K$
of one or two differences leaves maximum surplus
at most one in $U/K$, by girth and slack three.
Use $\E(21)$. This gives the single pair, the single
triple and the choice of two out of six by
\cite[Lemma~4.2]{Fibr}. For the triple and pair
suppose $\dim K=3$. For $K\subsetneq F\subseteq U$
adjoining the two representatives gains five labels
in two dimensions, still in a proper subspace.
Thus $\delta(F)\ge4$ and at dimension five it is
at least five. The surplus in $U/K$ is at most two
with equality impossible at dimension two.

For three out of ten use \cite[Lemma~2.2]{Inc}.
The exclusion of slack four with three outside
pairs in ranks five and six uses affine rank
twelve or eleven here. Indeed after the first
two identifications the residual total surplus is
at most four, proper surplus at most one, and a
double remains if the total surplus is four.
A proper space of surplus one can be solved
affinely by homogenization and $\E(21)$. The remaining
affine problem has nonpositive proper surplus and
total at most three. Its rank $l$ is at most eleven,
and at least five. Indeed the corresponding
$l$-dimensional subcode uses at most $2l+5$ positions,
restoring both mergers, so $l=1$ is impossible
and for $l\ge2$ we need $2l+5\ge l+10$ by $d_2$.
For any such residual problem of rank five through
twelve, homogenization has total surplus at most two.
Proper surplus above zero occurs only in dimension
$l$ when the projection is full, with surplus at
most three. Solve by the surplus test or recognition
there and extend, or solve by the surplus test on
the whole homogenization.

Thus only total surplus four and nonpositive proper
surplus need attention. Choose a permitted value
on the remaining double and project along it,
as in \cite[Lemma~5.1]{Piv}. Avoid also the at most
one value compatible with simultaneous equality to
the remaining exclusions. Indeed the remaining labels
span or a word has weight at most four, counting
also the two prior mergers. After projection the
proper surplus is nonpositive. Homogenizing now gives
rank eleven or twelve and maximum surplus at most
three, with positive surplus possible only in the
last two dimensions, by the extra value avoided.
Use the surplus test or recognition on a smallest
space of surplus three and extend.
With the exclusion
available, the unmarked choice and the low-dimensional
slack checks of \cite[Lemma~5.2]{Piv} apply.
The resulting local quotient for three independent
differences has rank at most seven, so no higher
slack condition is needed. In particular a smallest
space attaining surplus three has dimension between
five and seven and recognition applies.
\end{proof}

\subsection{Directed choices of identifications}\label{directed}

We give a criterion useful for three simultaneous
checks. Prescribe groups of weights three or four.
For distinct groups $i,j$, write $i\to j$ if the
correction is known to succeed after identifying
any three at $i$ and any two at $j$. We only use
projections with $a\le13$. As usual these statements
about lists concern every target and every choice
of the forbidden values after identification.

\begin{lemma}\label{cycle}
A witness exists if there is an arrow involving a
group of weight four and one of weight three, or
a directed cycle of length three on triples.
\end{lemma}
\begin{proof}
Fix a triple in each of two groups with an arrow.
Their six labels have rank $b=5$ or $6$ by slack
three. This is two more than the rank of the sum
of their spaces of differences, since their images
have distinct directions. If the indicated choice
is obstructed for every pair in the target triple,
Lemma~\ref{seventeenmerge} implies that their span
contains at least $2b-9$ marks. This is also the
most it can contain. For $b=5$ we need at least
one. For $b=6$ the three pair differences in the
target have distinct directions modulo the source
difference space, which contains no mark by girth.
Thus obstruction needs three marks, with distinct
directions modulo that space.

With a fourth member in either group take all seven
labels. In rank five no mark is possible. In rank
six we can choose the two triples to span rank six.
Indeed the extra group's three-dimensional difference
space meets the other's in dimension one. Take a
triple whose differences miss this line, possible
by omitting a vertex having a nonzero coefficient
in the affine difference expressing its direction.
The three required marks now exceed the bound of
two. In rank seven the bound is three by slack four,
so all choices of the triple would use the same three
marks. Their spans intersect just in the other
triple's span by independence, contradicting girth.

Suppose instead that three arrows give a directed
cycle on three triples. Consecutive edges with ranks
$b,c$ cannot share a required mark. If one mark is
shared the rank of their union is at most $b+c-4$
since the shared triple spans no mark. With just one
shared mark there are
$9+(2b-9)+(2c-9)-1$ labels, too many. With at least
two, both ranks are six. On the edge going out of
the common triple the marks have distinct directions
modulo that triple. Thus the rank of the union is at
most seven, and even three shared marks leave twelve
labels, impossible. Also two edges cannot both have
rank five, since their two marks and nine labels
would be in rank at most seven. Therefore if there
are $u=0$ or $1$ rank-five edges, the union has
rank at most $9-u$ and at least $18-2u$ labels.
This contradicts slack three.
\end{proof}

\subsection{The projection bounds}

\begin{theorem}\label{seventeen}
There is no list in $\mathcal C_2(17)$.
\end{theorem}
\begin{proof}
By Corollary~\ref{fivegone} the weighted root argument
gives $q\le4$. In the usual notation the bounds are
\[
  k=17-a\ge16-2q-h,\quad
  0\le c\le31-5q-h-k\le15-3q,\quad w\le19+k-h .
\]
There are $k+c$ distinct projected directions.
A group of size one is called a unit, one of size
two a double. The homogeneous corrections on these
directions form a code, the kernel of a rank-$c$
check matrix. Its words and pencils have support
of weight at least eight and twelve respectively.
The check row space has minimum support three
since its words are relations on distinct directions.
In particular the lightest $c+1$ and $c+2$ positions
weigh at least eight and twelve respectively.
A group of size $p_i$ has a list of at least $5-p_i$
permitted values for correction, improved by any
identifications. We may set the remaining target
of the checks after fixing other positions.

For $q\le1$ the two identifications and single-axis
contraction of \cite[Section~8.2]{Polar} give
ranks fifteen and fourteen, with surplus two and
proper equality possible only in the second case
in dimension thirteen. Use the surplus test.
For $q=2$ the $(c+2)$nd weight is at least two
since $c\le9$. We need $w\ge12+2(k-2)$ whereas
$w\le2k+7$.

For $q=3$ we have $k\ge7$, $c\le6$, $w\le2k+9$,
so the $(c+2)$nd weight is two. Thus $c\ge4$, and
for $s$ units and excess $e$ above two on the larger
groups we have
\[
               2c-9+e\le s\le2c-8 .
\]
There is at most one triple and no larger group.
For four checks use nine doubles as in
\cite[Section~8.2]{Polar}, since there are at least
ten. For five checks there are one or two units
with at least eleven or nine doubles respectively,
so the same argument with the rank-five
tests of \cite[Section~5]{Inc} applies. In particular
the original row support condition applies before
discarding any triple. For six checks there are
three or four units with at least ten or eight doubles
respectively. These are exactly the hypotheses in
the corresponding parts of \cite[Section~6]{Cubic},
with no need to identify any larger group. All these
identifications use Lemma~\ref{seventeenmerge} in
dimension at most ten.

Let $q=4$, so $c\le3$, $k\ge8-h\ge4$,
$w\le2k+11$. One or no checks would require
$4(k+1)$ positions. For two checks the fourth
weight is at least three. At $k\ge5$ two of the
first seven check columns are dependent, so the
sixth and seventh weights sum to at least eight.
Thus $w\ge12+3+8+4(k-5)$, impossible. At $k=4$
only $333333$ and $333334$ are possible. In the
first case identify a pair in each of two distinct
groups as in \cite[Lemma~4.2]{Proj}. In the second
identify three in the four and two in another
group by the proof of Lemma~\ref{cycle}. The
two checks now have lists of sizes at least
$3,3,2,2,2,2$ in six distinct directions. Indeed
each pair of check columns is independent by
weight eight. Apply \cite[Lemma~4.1]{Proj}.

For three checks the fifth weight is at least three,
so $w\ge12+3(k-2)$ gives $k\le5$. At five the column quotient by the first check
column forces two of the last seven images to
be dependent. Thus $p_1+p_7+p_8\ge8$, ruling out
$12333333$ and leaving only $22233333$. Use \cite[Section~11.2]{Polar},
which needs just one full triple identification.
At four the first five weights sum to at least
twelve and the last two to at least six, with
total at most nineteen. This gives the following
calculation in \texttt{choices.cpp}.
\begin{center}
\begin{tabular}{crrrr}
\toprule
Weights&Visits&Triple&Arrow with four&Cycle\\
\midrule
1233333&440&440&0&0\\
2223333&1232&1232&0&0\\
1333333&600&0&0&600\\
2233333&6800&0&0&6800\\
1233334&9056&0&9056&0\\
2223334&12800&0&12800&0\\
\bottomrule
\end{tabular}
\end{center}

Each pair of columns is independent and the three
lightest are independent by the word bound. Fix
those three as a basis and take the remaining
distinct projective points of the plane in increasing
order within each block of equal weight. Require
the lightest three and four points on each line,
when present, to weigh at least eight and twelve
respectively. No line contains more than four points
by the row support test.

For column forms $L_i$ in three variables, try all
exponents of sum twelve bounded above by $4-p_i$
plus the number of identifications at position $i$.
The coefficient of the product of fourth powers in
$\prod_i L_i^{e_i}$ is tested by summation on the
projective plane. A nonzero coefficient suffices
for every target by \cite[Section~4.2]{Cubic},
the coefficient test from the Combinatorial
Nullstellensatz \cite{CN}. First try each possible single triple
identification until one succeeds. Next build the directed graph using
the coefficient test after two identifications at
the source and one at the target. Each remaining
case passes by Lemma~\ref{cycle}. This finishes
the proof.
\end{proof}

\section{One extra linear form in rank twenty-two}\label{oneextra}

Assume $\E(22)$ fails. By $\E(21)$ and extension
from a maximizing subspace there is a member $M$
of $\mathcal C_1(22)$, with forty-five labels.
We may now use the surplus test with surplus two
also allowed in rank seventeen.

\begin{lemma}\label{support22}
The girth is at least five, $d_1\ge8$ and $d_2\ge12$.
Proper slack is at least three from rank three on,
and at least four in rank seven and from rank eleven on.
\end{lemma}
\begin{proof}
Use \cite[Lemma~11.1]{Polar} with the following
endpoints. The contractions of six labels in rank
four, eight in rank five and weight seven have ranks
twenty, nineteen and nineteen. The single-axis test
for slack two has rank at most seventeen. The two-axis
test for eleven in rank seven has rank seventeen,
and proper surplus two only in ranks fifteen and sixteen.
The support-ten pencil tests produce thirty-six labels
in rank nineteen or thirty-five in rank eighteen,
and at eleven we get thirty-five in rank eighteen or
thirty-four in rank seventeen or eighteen. All the
same proper surplus tests apply with the upper rank
for surplus two raised to seventeen. For slack three
in rank at least eleven, the codimension $k$ is
between four and eleven by the Griesmer bound on
$2k+4$ positions. The single-axis test gives rank
$k+1$, total surplus three and proper surplus two
only in dimension $k$. Apply Theorem~\ref{rank12}
at the upper endpoint.
\end{proof}

We record two facts used in solving on projections.
First, in a kernel $U$ of dimension at most sixteen
one may make the identifications of
\cite[Lemma~2.2]{Cubic}, including three doubles
out of ten. To verify the rank changes in
\cite[Lemma~2.2]{Inc}, the affine rank for slack
four in dimensions five and six is now seventeen
or sixteen. After two identifications the total
surplus is at most three, with proper surplus at most
one. Split first at any proper subspace of surplus
one, or, if proper surplus is nonpositive and total
three, fix a value on the third double avoiding
simultaneous equality on the remaining labels.
The latter span by distance, as in
Lemma~\ref{seventeenmerge}. The homogenized ranks
are then at most seventeen and maximum surplus at
most two, with equality only in the last two dimensions
for the double construction. More explicitly after
splitting, the proper part has affine maximum one
and the quotient has nonpositive proper and at most
two total surplus. If its rank is two or less, the
outside weight including the two prior identifications
is at most eight on a pencil, or at most six on a word.
If no split is made and total surplus is at most two,
homogenization in rank at most eighteen has total
surplus at most one, and surplus two only over
the full projection in dimension at most seventeen.
The rest of the ten-double proof uses slack four
in rank seven and in high ranks as before. We may
also use the heavy-group construction of
\cite[Section~2.3]{Columns} and the triple and pair
construction of Lemma~\ref{seventeenmerge} when
$\dim U\le16$. Their proofs need only the stated
slack and girth bounds and the same local surplus
tests. For the heavy-group construction with up
to three differences, the preimage rank at slack
three is at most ten and thus the quotient rank
at surplus three at most seven.

Second, any blocking list in rank eighteen of
length thirty-eight and nonpositive proper surplus
has minimum weight at least eight. This is the
initial argument in Lemma~\ref{support17}, through
the weight-seven contraction. It uses $\E(21)$
and the surplus test through seventeen. In particular
a list in that ambient dimension and length admitting
a nonzero functional supported on at most seven
positions is solvable if proper surplus is at most
one. If a proper space attains one solve on it and
extend in the affine quotient with total surplus one
and nonpositive proper surplus by homogenization.
The same conclusion holds with proper surplus two
allowed in ranks three through seventeen. Solve
a proper maximizer of surplus two and extend.

With the previous notation, after the root
\[
         k\ge21-2q-h,\qquad c\le19-3q,\qquad
                  w\le23+k-h .
\]
Indeed at $q\ge7$ the degree constraint requires
$m_0\ge40$ and the rank bound at the root gives
$21\le m_0-5-3q\le19$, impossible.
Thus $q\le6$ and $k\ge3$. We first address the
largest value of $q$.

\subsection{Two active groups of total weight eight}

\begin{lemma}\label{pair22}
In a rank-three projection with at most twenty nonzero
positions on at most four directions, there are exactly
four directions forming a circuit, with weights
$4555$, $4556$ or $5555$.
\end{lemma}
\begin{proof}
At three directions we need at least twenty-four
positions. A coloop among four would need weight eight,
leaving at most twelve positions on three directions
of rank two. Thus it would have weight eight and the
others four each. Killing that coloop gives a rank-two
projection of type $444$. Without a coloop the four
form a circuit, and any two groups have combined
weight at least eight. If no two sum to eight,
sorting gives exactly the stated list.

Suppose therefore we have either the rank-two pattern
$444$ or the circuit with a pair of total weight eight.
The other group in the first case weighs four, and
the other two in the second case have smaller weight
at most six. Take the word on the active pair and
write $H$ for its kernel, $U$ for the kernel of the
projection. Use \cite[Proposition~7.1]{Crit}, as in
\cite[Lemma~8.2]{Polar}. Its choice of a merged four,
or of a triple and a pair in different groups, uses
only the independence of the active directions and
our girth and slack bounds. The differences span an
unmarked three-space $K\le U$. With the active values
normalized to one let $h$ be the sum of the five
remaining representatives. It belongs to $H$ and
is outside $U$. On $H/K$ take the thirty-seven
inactive labels and $h$. A witness suffices, since
the five remaining values with nonzero sum omit
a field element and we can shift by the word.
In rank eighteen the minimum-weight test above
applies if proper surplus is controlled. Indeed
in $H/U$ the one or two inactive directions
are independent, so we can leave at most six
positions and $h$ by killing the larger direction
when there are two.

We give the proper-space checks. For a preimage
$K\subsetneq F\subsetneq H$ the surplus is
$6-\delta(F)+\mathbf1_{h\in F}$. Adjoining the
merged groups gives $\delta(F)\ge5$ for the four,
and $\delta(F)\ge4$ for the triple and pair. If the
latter enlargement fills the space use $d_2\ge12$.
For the triple and pair the bound improves to five
when $\dim F=5$ by slack four in rank seven.
In all proper images of surplus three we have
$\delta(F)=4$, the triple and pair and $h$ present,
and the enlargement has slack three in rank
$\dim F+2\le10$. Thus a smallest image of surplus
three has dimension at most five. As usual simplify
lines first. A witness on a maximizer extends by
affine avoidance. At dimension five use recognition.
Dimensions three and four are excluded by
\cite[Proposition~7.1]{Crit}, in its argument using
the two complementary local evaluations. The
projective counts are unchanged. Below we check
the two-axis contraction with the new parameters.

For six distinct directions in dimension two the
bounds force five inactive labels and $h$ in a
five-space $F$. In the circuit case $h$ projects
to neither inactive direction in $H/U$ since the
circuit uses all four points. If the projection
of $F/K$ has rank two then at most three directions
occur in it. If the projection has rank one and
contains the image of $h$, no inactive direction
can project nontrivially, and the kernel in the
two-space has dimension one.

In the rank-two pattern $444$, if any one of the
three groups allows an unmarked four, choose that
one as active and make this merger at the outset.
For six distinct directions apply
\cite[Section~7]{Crit}. A representative of the
merged four enlarges $F$ to a six-space of slack
three. The complementary evaluation on the other
five exists because these give five distinct
directions after killing the four. It cannot extend
with at most one further position by distance eight.

Suppose instead that all three groups $A,B,C$
have a mark in their respective three-dimensional
difference spaces $X,Y,Z$. Use $A,B$ as active,
with a triple of $A$ and pair of $B$ and unmarked
three-space $K$. Suppose there is a six-direction
obstruction in $F/K$. Since $h\in F$ is outside $U$,
we have $\dim(F\cap U)=4$. At most one of the five
inactive labels can be in $U$. Thus all four members
of $C$ lie in $F$, and $Z\subseteq F\cap U$.
For a mark $m_C$ in $Z$ we have
$F\cap U=K+\spn{m_C}$.

The twelve original labels have rank at most
$2+\dim(X+Y+Z)$. Indeed $h$ combined with a multiple
of a representative of $C$ gives a vector of $F\cap U$.
Modulo the three difference spaces this is a relation
on the three representatives with all coefficients
nonzero, by the two positive counts summing to five.
Write $D=X+Y$. If $m_C\in D$ the rank is at most
eight, and the twelve labels together with marks
$m_A\in X,m_B\in Y,m_C\in Z$ would require all three
marks equal by slack three. Then $\dim D\le5$,
giving at least thirteen labels in rank at most seven,
impossible. If $m_C\notin D$ but $\dim D\le5$ we
again have rank at most eight with at least two
distinct marks, impossible. Thus $D=X\oplus Y$ has
dimension six, $Z\cap D$ has dimension two and is
contained in $K$. The twelve labels and the three
distinct marks force rank nine and saturate the
bound of fifteen there. In particular $m_A,m_B$
are the only marks in $D$.

Now every choice of a triple of $A$ and pair of $B$
has unmarked three-space $K'$ by directness and
girth. The intersection of all these $K'$ is zero,
since the four members of each group are independent.
Choose $K'$ not containing $Z\cap D$. Any new
six-direction obstruction would again put $Z$ and
$K'$ in a four-space, impossible. We may use this
new choice in all the preceding tests.

For clarity in these two-axis uses, we have a
slack-three space of rank $r=6,8,9$ with disjoint
complementary evaluations as in
\cite[Proposition~6.2]{Crit}. The first support
has size at most five and the second admits no
extension with at most one further position.
Writing $l=22-r$, the contraction has rank $l+2$
and total surplus two. The calculation there gives
for proper surplus $v\ge2$
\[
       \delta(F'+S)\le3-v+j-2z ,
\]
where $S$ is the slack-three space, $F'$ the
preimage, $z=\dim(F'\cap S)-(r-2)$ and $j\le z$
counts included axes. Thus $F'+S$ is full and at
most $4-v+j-2z$ outside labels are missing. For
$v\ge3$ the first evaluation extends with at most
one further position if $z=0$. If $z=1$ the only
possibility has $j=1$ and the missing evaluation
extends by zero. Both are impossible. Proper surplus
two therefore occurs only in dimension $l$ or
$l+1$. The surplus test applies for $r=8,9$.
At $r=6$ the original word now has weight at most
five, so the rank-eighteen test applies as well.
This proves the lemma.
\end{proof}

\subsection{Retaining the last shift}

Suppose $q=6$. We have $k\ge9-h$,
$w\le2k+14$, and $c\le1$. No checks would need
$8k$ positions, impossible. For one check every
two groups weigh at least eight, so $4(k+1)\le w$
and $3\le k\le5$. The same inequalities apply
to any projection in these ranks of length at most
$2k+14$ with at most $k+1$ directions.

For $k=4,5$ we can kill the largest group, leaving
rank $k-1$ and length at most $2(k-1)+14$ since
the largest weight is at least four. At rank four
the only possibilities are $44444$, $44445$,
$44446$, $44455$. Removing the largest gives
$4444$ or $4445$, impossible by Lemma~\ref{pair22}.
Thus we have $k=3$ and one of the three patterns
of that lemma. In particular $h=6$ and $a=19$.

For a successful sequence all six shifts must be
on triangles and all six exterior contractions are
used. The root and these steps absorb at least
twenty-five labels, with room for at most one
extra. There are exactly four final directions
and the entire budget for payments and omissions
is four. Thus no omission is possible. As in
Section~\ref{last}, simplify freely and prescribe
singleton pivots until reaching cohomological
degree one. While another triangle is needed
there must be a singleton, as at most one extra
position can be absorbed. No such pivot can be
paid for since no final group is a singleton.

Consider a reachable state in degree one without
any payments, with the exterior degree $x$ as low
as possible, simplified to distinct points with
their original multiplicities for counting. Its
nonzero group is $H^1_{5,x}$ in rank $5+x$ at length
at most $23+x$. All exterior contractions on a
nonzero class there are zero by this choice, since
otherwise we could contract and freely simplify.
Take a singleton pivot. A paid deletion cannot leave
nonzero cohomology and there is no spanning support
of size one. Therefore the division and connecting
map of \cite[Section~5]{Polar} gives a nonzero
triangle invariant on a line $T$. The polynomial
components have degree four and are divisible by
every direction modulo $T$, using the vanishing
of the exterior contractions. If $x>0$ at least
$3+x$ directions are needed. The only numerical
possibility is $x=1$ with a basis of four directions,
requiring thirty-two positions, impossible.

Thus $x=0$. Every triangle with nonzero invariant
leaves precisely the circuit of Lemma~\ref{pair22}.
At least two of the four groups off $T$ split into
more than one distinct point. Otherwise three groups
of total weight at least fourteen would be carried
by three points in rank five, contrary to $d_2$.
Take one split group and the plane it spans with $T$.
Extract a cubic coefficient in the complementary
variables giving a quadratic family with nonzero
invariant on $T$, as in \cite[Section~10.2]{Polar}.
Indeed modulo this plane the other three factors
of the invariant have nonzero product. As before
each line of nonzero triangle invariant in that
family has nonzero original invariant as well.

For any other such line $T'$ in the plane, the
remaining points of the plane project onto one
direction modulo $T'$. The other three groups
stay separate because no three points of the
circuit are collinear. Therefore each of these
three groups must project to just one direction.
For each split group among them, the join of two
distinct members meets both $T$ and $T'$ and is
outside the chosen plane. Thus that group lies
on a line through $T\cap T'$. Since another split
group exists, two different intersections on $T$
are impossible. In the quadrangle calculation this
rules out two nonzero diagonals, since then the
other three lines meet $T$ at different points.
With one nonzero diagonal the chosen group lies
on a second line through that labelled point $O$
of $T$, and all other split groups lie on lines
through $O$ as proved above. Projecting from
$O$ now gives rank four with at most twenty-two
positions on at most five directions. This was
excluded at the start of the argument.

\section{Solving the remaining systems in rank twenty-two}\label{systems}

For $q\le1$ use the first two identifications
and contraction of \cite[Section~11.1]{Polar}, in
ranks twenty and nineteen with maximum surplus one.
For $q=2,3,4,5$ apply the weight tests of
\cite[Section~2.2]{Columns}. Recall that $k+c$
is the number of groups. For nondecreasing weights
we have
\begin{equation}\label{test22}
 \sum_{i=1}^{c+1}p_i\ge8,\qquad
 \sum_{i=1}^{c+2}p_i\ge12,\qquad
 \sum_{i=1}^{c-2}p_i+p_{c+4}+p_{c+5}\ge8
\end{equation}
with the last inequality used for $c\ge2$.
All have $k\ge6$. The last test follows by projection
of the check columns as in Section~\ref{last}.
The short integer enumerations below can be reproduced
by \texttt{profiles.py}. For each $q,h$ use all
$1\le a\le1+2q+h$ and $k+c\le40-5q-h$, and choose
successive positive weights up to the remaining budget
of $45-a-h$ divided by the number of remaining positions,
including the current position.

\subsection{Small residual surplus}

Write $s,t,g$ for the numbers of units, doubles
and larger groups, $e$ for the total excess above
two on the larger ones, and set
\[
           b=w-2k-e,\qquad s=2c-b,\qquad d=t+g=k-c+b.
\]
When $q=2$ we have $k\ge15$, $w\le2k+6$ and
$10\le c\le13$. Indeed at most nine checks would
require $w\ge12+2(k-2)$ by the pencil test.
When $q=3$ we have $k\ge12$, $w\le2k+8$ and
$c\le10$. Here first treat $c=10$, $b\le6$.

Consider the span of all $d$ nonsingletons. We
have $d\le k-4$. If they have rank $d-\mu$
and the span contains $\eta$ units, its preimage
has slack at most $b-1-2\mu-\eta$. Thus $b\ge4$.
In any further quotient of dimension $l\ge2$ on
at most $2l+7$ labels we need at least $l+10$
directions by the same pencil argument. Accordingly
any space of codimension at least two in the first
quotient carrying at least twice its dimension plus
$e$ labels has at most its dimension plus $c-10$
directions. In particular $\mu+\eta\le c-10$.

If the preimage has rank below eleven then
$22-c+b-\mu\le10$, requiring $b=4$ and $\mu=3$,
contrary to slack three. So its slack is at least
four. We get
\[
         5+2\mu+\eta\le b\le6,\qquad
         \mu=0,\qquad \eta\le1 .
\]
For $q=2$ we have $e\le6-b$ and $t\ge2b-4$.
For $q=3$ we have $\eta=0$, $e\le8-b$ and
$t\ge2b-6$.

As in \cite[Section~3]{Columns}, identify the
members of $b-4$ doubles and reserve these as
units, together with the original units and a
further double. At $\eta=1$ all nonsingletons
are doubles. Reserve first a double participating
in the expression for that unit, then choose the
two identifications among at least seven others.
When two identifications are needed otherwise there
are at least six doubles and we can choose the
further one afterwards. A weight above four requires
$q=3$, $b=5$ and is then five, so we can still
make the one required double identification and
a pair in that group. Solve on the unreserved
nonsingletons using independence. They span no
reserved direction.

The remaining affine problem has rank $l=c-3$
and total surplus at most four. Keep two distinct
exclusions on the reserved double. We include
the bounds for this case. The solved span uses
twice its dimension plus $e$ labels, so a residual
hyperplane has surplus at most $b+2-8\le0$.
In codimension at least two and dimension $i\ge1$,
a space of nonnegative surplus contains at most
$i+3$ unsolved positions counted as directions
before solving, by the further quotient observation.
For the direction of the reserved double at most
one other position occurs, by the bounds on $\mu,\eta$.
Thus the surplus is at most $4-i$, and at most
$3-i$ away from the double.

Homogenize as in \cite[Section~3]{Columns}.
A space with proper projection has surplus at most
one after simplifying lines. Indeed containing the
new label loses one unit, and missing it allows
at most one lift per position. Over the full
projection both cases give surplus at most three.
Use the surplus test or a smallest space of surplus
three and recognition in rank $l$ or $l+1$, then
extend. Here $7\le l\le10$.

\subsection{Previously verified check bounds}

For $q=3$, $c\le9$ we have $w=2k+8$, exactly
$2c-8$ units and all remaining groups doubles.
Indeed the $(c+2)$nd weight is at least two by
\eqref{test22}, hence all the last $k-2$ are two.
These are the systems of \cite[Section~11.1]{Polar}.
Here $4\le c\le9$. At seven, eight and nine checks
the numbers of doubles are at least thirteen, twelve
and eleven, respectively. The orders $k$ are between
twelve and fifteen. The choices of nonzero values
on up to three lifts of unit relations are available
as there, in local rank at most ten by slack three
and $\E(21)$.

At $q=3$, $c=10$ there remain just $s=12,13$
and $e\le s-12$, with $t\ge10,8$ respectively.
Apply \cite[Sections~8 and~10]{Columns}. To make
the parameters explicit, the ten-check argument
at twelve uses just doubles besides the units,
allowing a single identification. At thirteen we
retain all doubles and at most one triple. The
rank and union bounds there use only the two
original support tests, with at least eight
doubles. The eight-double and eleven-double
reductions use homogenization in rank at most
$k+1\le16$. In particular the shift space on the
units has dimension at least $s-5$, and the
finite tests on its three-dimensional subspaces
are unchanged.

For $q=4$ we have $k\ge9$, $c\le7$ and
$w\le2k+10$. The $(c+2)$nd weight is two,
so $4\le c\le7$ and
$2c-10+e\le s\le2c-8$. With four checks there
are at least eleven doubles. With five checks
the counts of doubles at $s=0,1,2$ are at least
$14,12,10$. With six checks at $s=2,3,4$ they
are at least $13,11,9$. These cases use precisely
the earlier arguments in \cite[Section~11.1]{Polar}.
No weight exceeds four. For seven checks the
hypotheses used in \cite[Section~5]{Columns} hold
with $s=4,5,6$, $t\ge20-2s$ and $e\le s-4$.
We specify the change from the seventeen positions
at the start of that section. Here there can be
sixteen. At four units that section uses twelve
retained doubles and in the short-row argument
at most one triple. At five units it uses ten
retained doubles, and at six it uses eight.
Remaining positions may be fixed, except that
they can still participate in a preliminary
equation, where the original row support of at
least three holds. The case of three units is
not needed. The local rank is at most thirteen
and all identifications are available by
Section~\ref{oneextra}.

\subsection{Fifth projections}

\begin{theorem}\label{twentytwo}
Over $\F_5$ we have $\E(22)$.
\end{theorem}
\begin{proof}
Only $q=5$ remains. Here $k\ge6$, $c\le4$
and $w\le2k+12$. The tests \eqref{test22} leave
just $222333333$ below four checks, covered by
\cite[Proposition~4.1]{Cubic}. At four checks
with at least one unit the only possibilities
have $k=6$, with weights in the table below.
Use \cite[Section~6.1]{Columns} with one fewer
column.

Project the check columns from a unit. The remaining
nine points in the plane are distinct since each
pair weighs at most six. On each line three points
weigh at least seven, and four at least eleven.
A frame of the four lightest points exists, choosing
within ties. Indeed four doubles work immediately.
With one remaining unit and two doubles, the two
joins from the unit to these doubles miss every
triple, and the line of the doubles has at most
one triple. With two remaining units their joining
line contains no triple, and each line through
one unit has at most two triples. Thus after choosing
a first triple we can complete the frame in this
case too.

Fix this frame as the three coordinate points and
their sum. Choose the other five points in increasing
order among the other twenty-seven, requiring the
line bounds. Write the original column forms as $Z$
and $L_i(X)+h_i Z$ with three variables $X$. A shear
makes the first three heights zero. Not all other
heights vanish, since the five lightest of the nine
would then lie in rank three with weight eleven.
Use exponent three at $Z$. A nonzero value of
\[
      [X_1^4X_2^4X_3^4Z]\prod_{i=1}^9(L_i(X)+h_iZ)^{a_i}
\]
suffices for the coefficient test when
$\sum a_i=13$ and the exponent bounds hold. The
initial bounds $4-p_i$ sum to thirteen. In turn
increase the bound at one triple by two and
subtract two units of exponent in all ways.
These linear tests on the six heights are computed
in \texttt{heights.cpp} by summing the first
variation over the projective plane, as in the
cited calculation. A factor vanishing at a point
may contribute when it is the only such factor
used and has exponent one.
\begin{center}
\begin{tabular}{rrr}
\toprule
Weights&Visits&Rank six\\
\midrule
1113333333&7467&7467\\
1122333333&4140&4140\\
1222233333&25713&25713\\
\bottomrule
\end{tabular}
\end{center}
Thus at most one triple identification suffices.

At four checks without units we have $t\ge6$.
With at least nine doubles any group larger than
four is unique and has size at most six, with
eight doubles it has size at most five, and
with seven there are at least two triples and
no larger group than four. Use the nine-column
and eight-column calculations and the reduction
from seven doubles of \cite[Section~6.2]{Columns}.
Their hypotheses require every three double columns
independent and every five spanning, still true
after including a single triple among the columns.
These follow from the weight bounds.

Six doubles here require exactly four triples.
As in the same section take the six double columns
and one triple as seven, with product of forms $P$.
The form
\[
     Q(v,w)=[X_1^4 X_2^4 X_3^4 X_4^4]\,
          P^2(v^{\mathsf T}X)(w^{\mathsf T}X)
\]
has rank at least three. Any nonzero value on two
of the other triples, possibly equal, suffices.
This uses a pair identification in the selected
seventh position, and in the case of equality
a pair in one further prescribed triple. The
unmarked choice in these two triples and the
two-difference test are exactly as in
\cite[Section~6.2]{Columns}. Otherwise the other
three triple columns span a totally isotropic
space of dimension at most two. Applying this
for each choice puts the four distinct triple
columns on a line $L$.

Choose a triple identification and a pair in a
different triple, by the unmarked selection of
\cite[Lemma~9.1]{Polar}, with the local test of
Section~\ref{oneextra}. Every such selection will work.
The remaining lists
on $L$ have sizes at least $4,3,2,2$.
Their sums cover at least twenty-three of the
twenty-five points of $L$. Normalize the four
columns to $(0,1),(1,0),(1,1),(1,u)$ in this
order. For each of $u=2,3,4$, up to translation
and shrinking lists it suffices to test step one
at the four-set and steps one or two at the other
positions. The minimum of the eight sumset sizes
is twenty-three each time.

It suffices to find at least three sums on the
six doubles giving the specified target modulo $L$.
In the quotient their two check rows $A,B$ have
nonzero columns with at most three per direction.
Indeed one double on $L$ with three triples would
give a pencil of weight eleven. Four doubles in
one quotient direction together with one triple
would do the same in rank three. Since the doubles
span rank four before projection there is a further
row $H$ independent of $A,B$ on the doubles.

For any such rows we have
\begin{equation}\label{fibre}
              A(Y)^4B(Y)^4H(Y)^2\ne0\bmod (Y_i^3:1\le i\le6).
\end{equation}
Here is the full finite test. Up to projectivity
take the six directions in the order $(1,0),(0,1)$,
$(1,1),(1,2),(1,3),(1,4)$, with multiplicities, omitting trailing zeros,
\[
                 33,\ 321,\ 3111,\ 222,\ 2211,\ 221001,\ 21111,\ 111111 .
\]
Except for type $2211$ this requires prescribing
at most three directions, using missing directions
also. For $2211$ put the two doubles at zero and
infinity and one singleton at one. The other singleton
has slope $2,3$ or $4$. Inversion interchanges two
and three. The pattern $221001$ represents slope four.
Rescale the columns and clear $H$ at the first
column in each of the first two directions.
The test is unchanged since adjoining a multiple
of $A$ or $B$ contributes a fifth power. Try the
$156$ nonzero projective choices on the remaining
four positions. The program \texttt{fibres.py}
multiplies in the displayed quotient and checks
all $1248$ cases and the preceding sumsets.

If $H$ took at most two values $a,b$ on the fibre
of the target $(u,v)$ in the six three-element lists,
the polynomial
\[
       (1-(A-u)^4)(1-(B-v)^4)(H-a)(H-b)
\]
would vanish on the grid. This contradicts
\eqref{fibre} by the Combinatorial Nullstellensatz.
The three sums therefore exist, completing the
line case and the proof.
\end{proof}

\clearpage
\section{Scope and verification}

Theorem~\ref{main} follows from
Theorems~\ref{rank12}, \ref{seventeen} and \ref{twentytwo}.
The ancillary directory includes \texttt{replay.py},
which regenerates the profiles and the finite tables
from the stated parameters. It tests the witness
and spanning conditions directly on all invertible
matrices of order two with all additional nonzero
forms, and on selected higher orders including
twenty-two. It checks an invertible ternary matrix
with no witness as a negative control. These examples
test the interpretation of the assertions.

The principal checks are the shift spaces on
$144\,358$ weighted plane configurations, the
small multiplication ranks, the $30\,928$ systems
of three equations in rank seventeen, and the
$37\,320$ height calculations in rank twenty-two.
The fibre calculation distinguishes two arrangements
of type $2211$. The independent replication used
a different orbit enumeration for the planes,
multiplication in the original box for the rank
tests, and direct multiplication or differences for
the coefficient checks.

In Lean~4, \texttt{Counts.lean} verifies numerical
implications of the rank bounds, the critical
induction and the short projection arguments.
\texttt{Rows.lean} verifies the contradiction for
six rows and three extra columns in Lemma~\ref{box}
at length nine, starting from the two-row support
and three-row coefficient conditions. The derivation
of these conditions from the polynomial, the general
cohomology and geometric arguments, and the exhaustive
tables remain outside Lean. Neither the full theorem
here nor the unrestricted conjecture at five is
claimed as a formal result.

\section*{Contributions}

Nazeeh Abdul-Hadi initiated and directed the investigation.
He specified the starting dimension fifteen, the
rank-eleven and rank-twelve one-extra-form reduction,
and the requirement of independent checks. OpenAI Codex
developed the arguments, manuscript, programs and
formal proofs. Separate Codex sessions reviewed the
proofs and implemented independent checks.


\clearpage
\begin{thebibliography}{99}

\bibitem{Small}
N.~Abdul-Hadi,
\href{https://github.com/nazeeh111/open-mathematics/blob/a29bbe54b9e6418bc311226dcde9b7f8ef0c8af2/problems/27-alon-jaeger-tarsi/nowhere-zero.tex}{\emph{Nowhere-zero vectors and small hyperplane covers over the
five-element field}}, preprint (2026), GitHub revision a29bbe5.

\bibitem{Supports}
N.~Abdul-Hadi,
\href{https://github.com/nazeeh111/open-mathematics/blob/a29bbe54b9e6418bc311226dcde9b7f8ef0c8af2/problems/27-alon-jaeger-tarsi/supports.tex}{\emph{Small supports and restricted grids in the Alon--Jaeger--Tarsi problem}},
preprint (2026), GitHub revision a29bbe5.

\bibitem{Seven}
N.~Abdul-Hadi,
\href{https://github.com/nazeeh111/open-mathematics/blob/a29bbe54b9e6418bc311226dcde9b7f8ef0c8af2/problems/27-alon-jaeger-tarsi/seven.tex}{\emph{Nowhere-zero vectors over the seven-element field}},
preprint (2026), GitHub revision a29bbe5.

\bibitem{Proj}
N.~Abdul-Hadi,
\href{https://github.com/nazeeh111/open-mathematics/blob/658881e1c970d18469790008ca68f40cd568d2c3/problems/27-alon-jaeger-tarsi/projections.tex}{\emph{Projections and nowhere-zero vectors over the five-element field}},
preprint (2026), GitHub revision 658881e.

\bibitem{AT}
N.~Alon and M.~Tarsi,
\href{https://doi.org/10.1007/BF02125351}{A nowhere-zero point in linear mappings},
\emph{Combinatorica} \textbf{9} (1989), 393--395.

\bibitem{Fibr}
N.~Abdul-Hadi,
\href{https://github.com/nazeeh111/open-mathematics/blob/a1206ab25dda70f8c40eecdca4dd5c36f5c58830/problems/27-alon-jaeger-tarsi/fibres.tex}{\emph{Affine fibres and nowhere-zero vectors over the five-element field}},
preprint (2026), GitHub revision a1206ab.

\bibitem{Piv}
N.~Abdul-Hadi,
\href{https://github.com/nazeeh111/open-mathematics/blob/7315b34e46a9c235e84f97a7670fb40328c67de2/problems/27-alon-jaeger-tarsi/pivots.tex}{\emph{Pivots, parity checks and nowhere-zero vectors over the five-element field}},
preprint (2026), GitHub revision 7315b34.

\bibitem{Res}
N.~Abdul-Hadi,
\href{https://github.com/nazeeh111/open-mathematics/blob/a1384b40a91fc40f9519675340258092e5773a41/problems/27-alon-jaeger-tarsi/residues.tex}{\emph{Residues on triangles and quartic forms in the Alon--Jaeger--Tarsi problem}},
preprint (2026), GitHub revision a1384b4.

\bibitem{Inc}
N.~Abdul-Hadi,
\href{https://github.com/nazeeh111/open-mathematics/blob/a983d7d64dc7620925f0fc93725542aa714ad401/problems/27-alon-jaeger-tarsi/incidence.tex}{\emph{Incidences of short equations and nowhere-zero vectors in dimension twenty-four}},
preprint (2026), GitHub revision a983d7d.

\bibitem{Crit}
N.~Abdul-Hadi,
\href{https://github.com/nazeeh111/open-mathematics/blob/22e4ef867cced390f10fff549ecc2b08e138fe3f/problems/27-alon-jaeger-tarsi/critical.tex}{\emph{Exterior contraction and one extra form in the Alon--Jaeger--Tarsi problem}},
preprint (2026), GitHub revision 22e4ef8.

\bibitem{CN}
N.~Alon, \href{https://doi.org/10.1017/S0963548398003411}{Combinatorial Nullstellensatz},
\emph{Combin. Probab. Comput.} \textbf{8} (1999), 7--29.

\bibitem{Cubic}
N.~Abdul-Hadi,
\href{https://github.com/nazeeh111/open-mathematics/blob/236d8465dc580174be972e975b9d57fa0995ace1/problems/27-alon-jaeger-tarsi/cubic.tex}{\emph{Cubic conditions and nowhere-zero vectors in dimension twenty-five}},
preprint (2026), GitHub revision 236d846.

\bibitem{Polar}
N.~Abdul-Hadi,
\href{https://github.com/nazeeh111/open-mathematics/blob/8695b67daf58f4eea6527be6f0f8f4c618de46ae/problems/27-alon-jaeger-tarsi/polar.tex}{\emph{Polar forms and one extra linear form in the Alon--Jaeger--Tarsi problem}},
preprint (2026), GitHub revision 8695b67.

\bibitem{Columns}
N.~Abdul-Hadi,
\href{https://github.com/nazeeh111/open-mathematics/blob/fc1efec40b1482ff059c5771aa82c1716dcbbc79/problems/27-alon-jaeger-tarsi/columns.tex}{\emph{Combining columns and nowhere-zero vectors in dimension twenty-six}},
preprint (2026), GitHub revision fc1efec.

\bibitem{Jafari}
A.~Jafari,
\href{https://hexagonmath.org/2612.04439}{\emph{The Alon--Jaeger--Tarsi conjecture and graded injectivity}},
Hexagon 2612.04439v1 (2026).

\bibitem{Oli}
Oli Research,
\href{https://github.com/skishore23/Oli-Research/blob/a9eeee107f576bb1c7bf2a5b3645434fc51fd72e/studies/alon-jaeger-tarsi-uniform/MANUSCRIPT.md}{\emph{Uniform exponential Alon--Jaeger--Tarsi bounds}},
preprint (2026), GitHub revision a9eeee1.

\bibitem{Coll}
N.~Abdul-Hadi,
\href{https://github.com/nazeeh111/open-mathematics/blob/4736fad32d4b9b2e6759e91af1a408f7ac53ddd1/problems/27-alon-jaeger-tarsi/collisions.tex}{\emph{Collisions in projections and nowhere-zero vectors in
dimension twenty-one}}, preprint (2026), GitHub revision 4736fad.

\bibitem{Ed}
J.~Edmonds, Matroid partition, in \emph{Mathematics of the Decision
Sciences, Part I}, Lectures in Applied Mathematics, vol.~11,
American Mathematical Society, 1968, 335--345.

\bibitem{TCS}
Y.~Luo, Z.~Liu, Y.~Yuan, Z.~Yang and A.~C.-C.~Yao,
TCSExam: Evaluating frontier LLMs on the full range of TCS research,
\href{https://arxiv.org/abs/2611.07962}{arXiv:2611.07962} (2026).

\bibitem{NP}
J.~Nagy and P.~P.~Pach,
\href{https://doi.org/10.4171/JEMS/1640}{The Alon--Jaeger--Tarsi conjecture via group ring identities},
\emph{J. Eur. Math. Soc.}, published online (2025).

\bibitem{PW}
Q.~Peng and P.~Wu,
\href{https://doi.org/10.5281/zenodo.25056221}{\emph{The Alon--Jaeger--Tarsi conjecture for primes at least 37}},
preprint (2026), doi:10.5281/zenodo.25056221.

\bibitem{RSI}
SII MathRSI Team,
\href{https://github.com/lisresearchgroup/math-rsi/blob/8db0fda3c6357d7e6d132e1a67956b36a8d7ba2d/case-studies/ajt/paper.tex}{\emph{The Alon--Jaeger--Tarsi conjecture over the five-element
field in dimensions ten through thirteen}}, preprint (2026),
GitHub revision 8db0fda.

\bibitem{WP}
P.~Wu and Q.~Peng,
\href{https://github.com/zxcipo753/alon-jaeger-tarsi-f7-independent-face-cohomology/blob/3fdc5c9445b754c335da6ae91cc9be8dd455ae05/main.tex}{\emph{Independent-face cohomology and the Alon--Jaeger--Tarsi
conjecture over $\F_7$}}, preprint (2026), version 1.1.0,
\href{https://doi.org/10.5281/zenodo.25404076}{doi:10.5281/zenodo.25404076}.

\end{thebibliography}
\end{document}